\documentclass[11pt,a4paper]{amsart}

\newcommand{\SongAffiliation}{School of Computer Science, Wuhan University, Wuhan 430072, China}
\newcommand{\SongEmail}{liuqingdamafen@whu.edu.cn}

\newcommand{\CaoAffiliation}{School of Engineering, The University of Manchester, Manchester M13 9PL, United Kingdom}
\newcommand{\CaoEmail}{ruifeng.cao@manchester.ac.uk}

\usepackage[margin=24mm]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\norm}[1]{\lVert #1 \rVert}

\title[Certified Algebraic Exclusion in Lean~4]{Certified Quantitative Algebraic Exclusion for Feigenbaum and Classical Constants in Lean~4}

\author[R.~Cao]{Ruifeng Cao\textsuperscript{1,*}}
\address{\CaoAffiliation}
\email{\CaoEmail}
\urladdr{https://orcid.org/0000-0001-9077-9561}
\author[X.~Song]{Xidan Song\textsuperscript{2,*}}
\address{\SongAffiliation}
\email{\SongEmail}
\urladdr{https://orcid.org/0000-0003-2612-6296}
\thanks{\textsuperscript{1}\CaoAffiliation. \textsuperscript{2}\SongAffiliation.}
\thanks{\textsuperscript{*}These authors contributed equally to this work (joint first authors) and are co-corresponding authors: Ruifeng Cao (\href{mailto:ruifeng.cao@manchester.ac.uk}{\nolinkurl{ruifeng.cao@manchester.ac.uk}}; ORCID: \href{https://orcid.org/0000-0001-9077-9561}{\nolinkurl{0000-0001-9077-9561}}) and Xidan Song (\href{mailto:liuqingdamafen@whu.edu.cn}{\nolinkurl{liuqingdamafen@whu.edu.cn}}; ORCID: \href{https://orcid.org/0000-0003-2612-6296}{\nolinkurl{0000-0003-2612-6296}}).}

\subjclass[2020]{Primary 11Y40, 68V20; Secondary 11J82, 37E05, 65G20}
\keywords{Feigenbaum constants, algebraic exclusion, Lean~4, lattice certificates, interval arithmetic, Farey fractions}

\date{December 23, 2026}

\begin{document}

\begin{abstract}
We present a Lean~4 framework that verifies finite quantitative algebraic-exclusion theorems from externally generated integer certificates, without formalizing lattice reduction inside the proof assistant. Each theorem rules out every nonzero integer polynomial at or below a specified degree and Euclidean norm, alongside Farey rational-denominator lower bounds. Our trust architecture separates Tier~A instances (enclosures proved internally from Mathlib definitions) from Tier~C instances (accepting a published rigorous enclosure as an explicit premise). All Lean-certified modules pass kernel rechecking at zero trust level on Lean~4.19.0 with zero placeholders, zero native boolean reflection, and only the three standard axioms of propositional extensionality, classical choice, and quotient soundness.

In Tier~A, we certify the sum and product of Euler's number and pi through degree $40$ (bounds $17{,}433{,}475{,}778$ and $15{,}221{,}894{,}379$; Farey bounds above $5.3\times10^{25}$ and $1.7\times10^{26}$). In Tier~C, conditioned on published $500$-digit enclosures of the period-doubling Feigenbaum constants (near $4.6692016$ and $2.5029078$), we certify exclusions through degree $50$ (Euclidean-norm bounds $375{,}463{,}480$ and $343{,}087{,}727$, reaching $7.46\times10^{82}$ for the spatial scaling constant at degree $5$) and Farey bounds above $8.8\times10^{249}$ and $3.2\times10^{250}$. We prove soundness of a bounded-error triangular dual checker, verify degree-$120$ candidates ($318$ and $329$) externally in exact integers, and derive a heuristic precision-loss estimate proposing $10{,}500$ rigorous digits as a working precision to surpass uncertified degree-$120$ PSLQ bounds. Irrationality and transcendence remain open for all four constants.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

The irrationality and transcendence of the classical period-doubling Feigenbaum constants, approximately $4.66920160910299$ for the parameter-scaling constant and $2.50290787509589$ for the positive spatial-scaling constant, remain open problems in dynamics and number theory. Both constants arise from the universal renormalization equation for an even real-analytic fixed point normalized to unity at the origin: the spatial constant is the magnitude of the coordinate rescaling factor, and the parameter constant is the unique expanding eigenvalue of the linearized renormalization operator. Rigorous computer-assisted enclosures have reached roughly $400$ to $500$ decimal digits~\cite{Burbanks2021,Breden2024}, while uncertified floating-point calculations have exceeded $10{,}000$ digits~\cite{Molteni2016}. From those uncertified values and PSLQ searches, Molteni~\cite[Theorem~4.1]{Molteni2016} reported that no nonzero integer polynomial of degree at most $120$ and Euclidean coefficient norm at most $1.5\times10^{79}$ vanishes at either Feigenbaum constant.

Qualitative transcendence proofs for individual classical constants have been formalized in interactive theorem provers, and standalone lattice-reduction checkers exist in Lean~4. However, no reusable Lean~4 pipeline currently accepts real-number enclosures and emits end-to-end machine-checked quantitative algebraic-exclusion theorems at degrees $40$, $50$, and beyond; nor has Lanford's fixed-point proof~\cite{Lanford1982} been formalized in Lean~4. In a recent position paper on computer-assisted formal mathematics, Jiang, Liang, et~al.~\cite[\S5.4]{Jiang2026} highlighted the problem of enabling numerical computations to emit proof certificates suitable for interactive theorem prover reconstruction.

Quantitative algebraic exclusion also protects against specification drift. Formalizing an open theorem can accidentally verify a weakened surrogate if an implicit hypothesis is dropped~\cite[Appendix~C.1.3]{Jiang2026}. By contrast, the target contract of a finite exclusion theorem is completely elementary: given an explicit rational interval containing a real constant, no nonzero integer polynomial at or below a stated degree and Euclidean coefficient norm vanishes at that constant. There are no hidden regularity assumptions, no auxiliary limit quantifiers, and no ambiguity in the formalized statement.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig1_pipeline_overview.pdf}
\caption{Trust-base separation and verify-the-certificate architecture. Tier~A sources (internal Mathlib bounds for Euler's number and pi at $54$--$512$ decimal digits), Tier~C external $500$-digit rational intervals (with negative-to-positive endpoint reversal for the spatial scaling constant), and untrusted lattice-reduction searches feed the Lean~4.19.0 kernel boundary (dashed box, verified at zero trust level with only three standard axioms). Candidate degree-$120$ pure-integer certificates lie strictly outside the Lean-certified core.}
\label{fig:pipeline}
\end{figure}

To make every assumption auditable, in Figure~\ref{fig:pipeline} we separate two Lean-certified trust bases from one non-Lean status. In Tier~A (fully internal and unconditional), the interval enclosure is proved entirely inside Lean~4 from standard Mathlib definitions, so the trusted computing base consists solely of the Lean~4 kernel and its three standard axioms. In Tier~C (conditional on a published rigorous enclosure), the entire algebraic deduction is checked inside the Lean~4 kernel, while the rational interval hypothesis is imported from a cited rigorous-numerics publication. A third status, external exact-integer verification, applies strictly to candidate degree-$120$ certificates checked by an independent arbitrary-precision Python integer verifier whose Lean~4 compilation has not yet completed; such candidates are never counted inside the Lean-certified core.

The rest of this paper develops this pipeline from arithmetic foundations to certified milestones. Section~\ref{sec:arithmetic} introduces unified notation, outward-rounded dyadic arithmetic, Farey denominator lower bounds, and unconditional Tier~A enclosures for Euler's number, pi, their sum, and their product up to $512$ decimal digits. Section~\ref{sec:lattice} constructs three progressively leaner verify-the-certificate lattice checkers inside Lean~4, proves soundness of the general bounded-error triangular dual interface, and specifies the resulting verification procedure as Algorithm~\ref{alg:tri-verify}. Section~\ref{sec:results} summarizes the certified bounds across Tier~A, Tier~C, and the external degree-$120$ candidates, derives a heuristic power-evaluation precision-loss estimate proposing $10{,}500$ rigorous decimal digits as a working precision for surpassing Molteni's degree-$120$ threshold, and explains how a companion fixed-point enclosure removes the Tier~C interval premise. Section~\ref{sec:availability} documents exact replay provenance and archived verification artifacts, while Appendix~\ref{app:ledger} collects the complete degree-by-degree exclusion ledger and the theorem-to-module provenance table. Throughout, no claim of irrationality or transcendence is made for either Feigenbaum constant or for the sum or product of Euler's constant and pi.

\section{Outward Dyadic Arithmetic, Farey Brackets, and Tier~A Enclosures}\label{sec:arithmetic}

Before formulating the algebraic-exclusion contract, we fix global notation in Table~\ref{tab:notation}, enforcing one symbol per mathematical object across the main text, Algorithm~\ref{alg:tri-verify}, figures, and Appendix~\ref{app:ledger}. In particular, we reserve $p_{\mathrm{bin}}$ for the binary precision exponent of dyadic intervals, $P$ for an integer polynomial, and $\mathcal{P}$ for a decimal digit count.

\begin{table}[ht]
\centering
\caption{Summary of unified notation across Sections~\ref{sec:arithmetic}--\ref{sec:results}, Algorithm~\ref{alg:tri-verify}, and Appendix~\ref{app:ledger}.}
\label{tab:notation}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Definition and intuitive meaning & First appearance \\
\midrule
$\delta, \alpha$ & Period-doubling parameter and positive spatial scaling constants & Eq.~\eqref{eq:feig-digits} \\
$\sigma = -\alpha^{-1}$ & Negative scaling parameter reported in published enclosures & Eq.~\eqref{eq:alpha-flip} \\
$P(X) = \sum_{i=0}^D a_i X^i$ & Nonzero integer polynomial of degree $d \le D$ & Eq.~\eqref{eq:exclusion-contract} \\
$D, H$ & Maximum polynomial degree and Euclidean norm bound $\norm{P}_2 \le H$ & Eq.~\eqref{eq:exclusion-contract} \\
$H_\infty(P), h_{\mathrm{Weil}}$ & Naive height $\max_i |a_i|$ and logarithmic Weil height $d^{-1}\log M(P)$ & Eq.~\eqref{eq:height-cmp} \\
$[x_-, x_+]$ & Rational enclosure with $x_- = \nu_-/\kappa_-, x_+ = \nu_+/\kappa_+$ ($\kappa_\pm \in \N_{>0}$) & Eq.~\eqref{eq:exclusion-contract} \\
$c_1/k_1, c_2/k_2$ & Adjacent Farey neighbors satisfying $c_2 k_1 - c_1 k_2 = 1$ & Prop.~\ref{prop:farey} \\
$K_{\min}$ & Certified rational denominator floor $k_1 + k_2$ at degree $D=1$ & Eq.~\eqref{eq:farey-kmin} \\
$[\mu_- 2^{-p_{\mathrm{bin}}}, \mu_+ 2^{-p_{\mathrm{bin}}}]$ & Dyadic interval with $(\mu_-, \mu_+) \in \Z^2$ at binary precision $p_{\mathrm{bin}}$ & Eq.~\eqref{eq:dyadic-round} \\
$N_{\mathrm{Tay}}, t_k$ & Taylor truncation order for $e$ and half-angle cosine $2\cos(\pi/2^{k+1})$ & Eqs.~\eqref{eq:exp-tail}--\eqref{eq:pi-half} \\
$N, m_i, \varepsilon_i$ & Integer lattice scale, approximations to $Nx^i$, error bounds & Eq.~\eqref{eq:coord-err} \\
$B, B', V, C$ & Embedding basis $[I_{D+1}\mid m]$, reduced basis, recovery, dual matrix & Eq.~\eqref{eq:basis-mat} \\
$\gamma_0,\dots,\gamma_D$ & Positive rational Gram--Schmidt pivots in $LDL^{\mathsf T}$ checker & Eq.~\eqref{eq:ldl-id} \\
$q_{\mathrm{com}}, S_{\max}$ & Common dual scalar ($B'C = q_{\mathrm{com}} I_{D+1}$) and column-norm cap & Eq.~\eqref{eq:dual-common} \\
$q_0,\dots,q_D$ & Per-column positive integer pivots in triangular dual checker & Thm.~\ref{thm:triangular} \\
$Q_{\mathrm{grid}}, r_i, F$ & Error grid denominator, integer numerators, lift factor numerator & Thm.~\ref{thm:triangular} \\
$B_{\mathrm{rad}}$ & Radix for packed Horner residual checks ($B_{\mathrm{rad}} > 1$, $|e_j| < B_{\mathrm{rad}}$) & Eq.~\eqref{eq:radix-pack} \\
$k_{\mathrm{in}}, n_{\mathrm{blk}}$ & Matrix inner contraction dim.\ and encoded row-block length & Eq.~\eqref{eq:radix-pack} \\
$A_{\mathrm{b}}, B_{\mathrm{b}}, R_{\mathrm{b}}$ & Magnitude caps on factor entries and target entries & Eq.~\eqref{eq:radix-pack} \\
$I_{\mathrm{blk}}, J_{\mathrm{blk}}, \mathbf{1}_{i=j}$ & Checked row/column index blocks and Kronecker indicator & Alg.~\ref{alg:tri-verify} \\
$\mathcal{P}, \mathcal{P}'$ & Enclosure decimal digit count and effective lattice scaling exponent & Eq.~\eqref{eq:precision-budget} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Formal exclusion contract and height conventions}

The two classical period-doubling Feigenbaum constants admit the decimal expansions
\begin{equation}\label{eq:feig-digits}
\delta = 4.669201609102990671853\ldots, \qquad
\alpha = 2.502907875095892822283\ldots,
\end{equation}
where $\delta$ governs parameter bifurcation spacing and $\alpha$ governs spatial rescaling at the critical point. Given a rational interval $[x_-, x_+]$ enclosing a real target $x$, our Lean~4 library certifies the finite algebraic-exclusion contract
\begin{equation}\label{eq:exclusion-contract}
x \in [x_-, x_+] \;\Longrightarrow\;
\forall P \in \Z[X]\setminus\{0\},\quad
\deg P \le D \;\wedge\; \norm{P}_2 \le H \;\Longrightarrow\; P(x) \neq 0,
\end{equation}
where $x_- = \nu_-/\kappa_-$ and $x_+ = \nu_+/\kappa_+$ are rational numbers with $\kappa_-, \kappa_+ \in \N_{>0}$, the degree ceiling is $D \in \N_{>0}$, the norm ceiling is $H \in \N_{>0}$, and $\norm{P}_2 = \bigl(\sum_{i=0}^{D} a_i^2\bigr)^{1/2}$ is the Euclidean coefficient norm of $P(X) = \sum_{i=0}^{D} a_i X^i$. In words, Eq.~\eqref{eq:exclusion-contract} asserts that no nonzero integer polynomial inside the specified degree-and-norm ball can vanish anywhere on the closed rational interval containing the constant.

Because three distinct polynomial height measures appear in the Diophantine literature, we relate them explicitly for any nonzero $P \in \Z[X]$ of degree $d \le D$ with Mahler measure $M(P)$ and any complex root $\xi \in \C$ of $P$:
\begin{equation}\label{eq:height-cmp}
H_\infty(P) = \max_{0 \le i \le D} |a_i| \le \norm{P}_2 \le H, \qquad
h_{\mathrm{Weil}}(\xi) = \frac{1}{d}\log M(P) \le \frac{1}{d}\log \norm{P}_2 \le \frac{1}{d}\log H,
\end{equation}
where $H_\infty(P)$ is the naive coefficient height, $h_{\mathrm{Weil}}(\xi)$ is the absolute logarithmic Weil height, and the second chain follows from Mahler's inequality $M(P) \le \norm{P}_2$. In plain terms, a Euclidean-norm bound automatically rules out all polynomials whose largest coefficient satisfies $(D+1) H_\infty(P)^2 \le H^2$, and excludes every algebraic number whose minimal polynomial stays within the same degree and norm budget.

\subsection{Outward-rounded dyadic arithmetic and signed enclosures}

Native floating-point types in proof assistants are unverified and limited to $64$-bit mantissas, which cannot resolve $500$-digit enclosures. Our library instead represents fixed-scale dyadic intervals at a common binary precision $p_{\mathrm{bin}} \in \N$ as integer pairs $(\mu_-, \mu_+) \in \Z^2$ denoting the closed interval $[\mu_- 2^{-p_{\mathrm{bin}}}, \mu_+ 2^{-p_{\mathrm{bin}}}]$. Outward rounding of any rational quotient $n_{\mathrm{q}} / d_{\mathrm{q}}$ (with $n_{\mathrm{q}} \in \Z$ and $d_{\mathrm{q}} \in \N_{>0}$) is defined purely through Euclidean integer division:
\begin{equation}\label{eq:dyadic-round}
\mu_- = \left\lfloor \frac{n_{\mathrm{q}} \cdot 2^{p_{\mathrm{bin}}}}{d_{\mathrm{q}}} \right\rfloor, \qquad
\mu_+ = \left\lceil \frac{n_{\mathrm{q}} \cdot 2^{p_{\mathrm{bin}}}}{d_{\mathrm{q}}} \right\rceil,
\end{equation}
where $\lfloor\cdot\rfloor$ and $\lceil\cdot\rceil$ denote exact integer floor and ceiling division. Thus every rational endpoint is bracketed from below and above on the $2^{-p_{\mathrm{bin}}}$ grid with zero rounding drift; ring operations, sign-case multiplication, zero-excluding inversion, natural-number exponentiation, and certified integer square roots are all proved sound against $\R$ in Lean~4 using Mathlib.

For the Feigenbaum spatial constant, published rigorous tables commonly enclose the negative scaling parameter $\sigma = -\alpha^{-1} = -0.399535280523\ldots$~\cite{Breden2024}. To avoid sign errors during certificate import, we verify in exact rational arithmetic that the source interval $[\sigma_-, \sigma_+]$ satisfies $\sigma_- \le \sigma_+ < 0$ and reverse the endpoint order via
\begin{equation}\label{eq:alpha-flip}
\sigma_- \le \sigma_+ < 0 \;\Longrightarrow\; \alpha = -\frac{1}{\sigma} \in \bigl[-1/\sigma_-,\; -1/\sigma_+\bigr].
\end{equation}
Here $\sigma_-, \sigma_+ \in \Q$ are the negative lower and upper endpoints of the published enclosure; inversion of negative quantities reverses inequality order, placing the larger-magnitude reciprocal $-1/\sigma_-$ on the left and $-1/\sigma_+$ on the right.

\subsection{Farey denominator lower bounds at degree one}

At degree $D = 1$, excluding rational approximations requires no lattice matrix. Two adjacent Farey fractions bracketing the enclosure interval immediately yield a certified denominator floor.

\begin{proposition}[Farey denominator exclusion]\label{prop:farey}
Let $c_1, c_2 \in \Z$ and $k_1, k_2 \in \N_{>0}$ satisfy the unimodular condition $c_2 k_1 - c_1 k_2 = 1$. Suppose a real number $x$ lies in a closed interval $[x_-, x_+]$ strictly contained between those neighbors:
\begin{equation}\label{eq:farey-bracket}
\frac{c_1}{k_1} < x_- \le x \le x_+ < \frac{c_2}{k_2}.
\end{equation}
Then every rational representation $x = r_{\mathrm{num}} / k_{\mathrm{den}}$ with $r_{\mathrm{num}} \in \Z$ and $k_{\mathrm{den}} \in \N_{>0}$ obeys
\begin{equation}\label{eq:farey-kmin}
k_{\mathrm{den}} \ge K_{\min}, \qquad K_{\min} = k_1 + k_2.
\end{equation}
\end{proposition}

\paragraph{Intuitive interpretation.}
The mediant $(c_1 + c_2)/(k_1 + k_2)$ is the unique fraction of smallest denominator strictly between two adjacent Farey neighbors. Any fraction landing inside the tighter enclosure $[x_-, x_+]$ therefore carries denominator at least as large as the mediant's denominator $K_{\min}$, without requiring lowest-terms reduction.

\paragraph{Proof mechanism.}
Cross-multiplying Eq.~\eqref{eq:farey-bracket} turns both strict inequalities into integer gaps of at least $1$, and a positive linear combination uses the determinant-$1$ identity to isolate $k_{\mathrm{den}}$ on the left.

\begin{proof}
Suppose $x = r_{\mathrm{num}}/k_{\mathrm{den}}$ with $r_{\mathrm{num}} \in \Z$ and $k_{\mathrm{den}} \in \N_{>0}$. The strict inequalities in Eq.~\eqref{eq:farey-bracket} imply that the integers $k_1 r_{\mathrm{num}} - c_1 k_{\mathrm{den}}$ and $c_2 k_{\mathrm{den}} - k_2 r_{\mathrm{num}}$ are both at least $1$. Weighting them by $k_2$ and $k_1$ gives
\begin{equation}\label{eq:farey-proof}
k_{\mathrm{den}}(c_2 k_1 - c_1 k_2)
= k_2(k_1 r_{\mathrm{num}} - c_1 k_{\mathrm{den}}) + k_1(c_2 k_{\mathrm{den}} - k_2 r_{\mathrm{num}})
\ge k_2 + k_1.
\end{equation}
Substituting $c_2 k_1 - c_1 k_2 = 1$ yields $k_{\mathrm{den}} \ge k_1 + k_2 = K_{\min}$, proving Eq.~\eqref{eq:farey-kmin}.
\end{proof}

\subsection{Unconditional Tier~A enclosures of classical analytic constants}

To verify the end-to-end Tier~A pipeline independently of the open problem of formalizing Lanford's fixed point, we construct kernel-checked enclosures of Euler's number $e = \exp(1)$ and $\pi$ directly from standard Mathlib definitions at three working precisions ($54$, $104$, and $512$ decimal digits). For $e$, we sum the Taylor series to order $N_{\mathrm{Tay}} \ge 1$ and bound the omitted tail through Mathlib's nested Horner factorial chain:
\begin{equation}\label{eq:exp-tail}
0 \le e - \sum_{j=0}^{N_{\mathrm{Tay}}} \frac{1}{j!} \le \frac{1}{N_{\mathrm{Tay}}!\, N_{\mathrm{Tay}}} \qquad (N_{\mathrm{Tay}} \ge 1),
\end{equation}
where $N_{\mathrm{Tay}}$ is chosen so that the upper remainder lies below the target dyadic tolerance. Equation~\eqref{eq:exp-tail} traps Euler's number between a finite rational partial sum and that sum inflated by a single reciprocal factorial term.

For $\pi$, Machin's identity $16\arctan(1/5) - 4\arctan(1/239)$ is used strictly inside the untrusted generator to propose candidate rational bounds. Inside the Lean~4 kernel, $\pi$ is enclosed using Mathlib's iterated half-angle cosine sequence $t_k = 2\cos(\pi/2^{k+1})$, defined recursively by $t_0 = 0$ and $t_{k+1} = \sqrt{2 + t_k}$. The elementary inequalities $y - y^3/4 < \sin y < y$ (for $y \in (0, 1]$) yield
\begin{equation}\label{eq:pi-half}
2^{k+1}\sqrt{2 - t_k} < \pi < 2^{k+1}\sqrt{2 - t_k} + 4^{-k},
\end{equation}
where $k \in \N_{>0}$ is the halving depth and $t_k \in [0, 2)$ is bracketed outward via certified integer square-root witness inequalities. Geometrically, the lower side measures the half-perimeter of an inscribed regular $2^{k+1}$-gon, while the additive $4^{-k}$ margin dominates the arc-length deficit. Instantiating Eq.~\eqref{eq:pi-half} at $k \in \{94, 178, 856\}$ proves unconditional $54$-, $104$-, and $512$-digit enclosures of $\pi$ with zero external axioms and zero boolean reflection. Combining the enclosures of $e$ and $\pi$ through outward-rounded dyadic addition and multiplication yields unconditional Tier~A enclosures of $e + \pi = 5.85987448\ldots$ and $e \cdot \pi = 8.53973422\ldots$ at $\mathcal{P} \in \{50, 100, 500\}$ decimal digits (exact module mappings are collected in Appendix~\ref{app:ledger}).

\section{Verify-the-Certificate Lattice Exclusion and Bounded-Error Soundness}\label{sec:lattice}

Running lattice-basis reduction algorithms such as LLL or BKZ inside a proof assistant is numerically fragile and unnecessary. Every verifier in our framework instead accepts integer or rational certificate matrices emitted by an untrusted external search and checks elementary algebraic identities inside the Lean~4 kernel (Figure~\ref{fig:pipeline}).

\subsection{The embedding lattice and squared-norm ceiling}

Fix a degree cap $D \ge 1$, an integer scale $N \ge 1$, and a real constant $x$ inside a nonnegative rational interval $[x_-, x_+]$ (for all four constants studied here, $x_- > 1$). Choose integer approximations $m_0, \dots, m_D \in \Z$ to $N x^0, \dots, N x^D$ (setting $m_0 = N$) and nonnegative rational error caps $\varepsilon_0, \dots, \varepsilon_D$ obeying
\begin{equation}\label{eq:coord-err}
|m_i - N x^i| \le \varepsilon_i \qquad (0 \le i \le D).
\end{equation}
Here $m_i$ rounds the scaled power $N x^i$ to an integer, and $\varepsilon_i$ bounds the combined approximation and interval-width error. By monotonicity of $u \mapsto u^i$ on $[0, \infty)$, Eq.~\eqref{eq:coord-err} holds uniformly across the entire interval $[x_-, x_+]$ whenever $m_i - \varepsilon_i \le N x_-^i$ and $N x_+^i \le m_i + \varepsilon_i$ hold at the two rational endpoints.

Stacking the identity matrix beside the column vector $m = (m_0, \dots, m_D)^{\mathsf T}$ forms the $(D+1) \times (D+2)$ integer embedding basis
\begin{equation}\label{eq:basis-mat}
B = \begin{bmatrix} I_{D+1} & m \end{bmatrix} \in \Z^{(D+1)\times(D+2)}, \qquad m = (m_0, \dots, m_D)^{\mathsf T}.
\end{equation}
If a nonzero polynomial $P(X) = \sum_{i=0}^{D} a_i X^i$ vanishes at $x$ with coefficient vector $a = (a_0, \dots, a_D) \in \Z^{D+1}\setminus\{0\}$ satisfying $\norm{a}_2 \le H$, then the lattice vector $v = a B = (a_0, \dots, a_D, \sum_{i=0}^D a_i m_i) \in \Z^{D+2}$ has final coordinate
\begin{equation}\label{eq:final-coord}
v_{D+1} = \sum_{i=0}^{D} a_i m_i - N \sum_{i=0}^{D} a_i x^i = \sum_{i=0}^{D} a_i (m_i - N x^i),
\end{equation}
because $N P(x) = 0$ vanishes. Applying Cauchy--Schwarz together with Eq.~\eqref{eq:coord-err} bounds the squared Euclidean length of $v$:
\begin{equation}\label{eq:lift-bound}
\norm{v}_2^2 = \norm{a}_2^2 + v_{D+1}^2
\le \Bigl(1 + \sum_{i=0}^{D} \varepsilon_i^2\Bigr)\norm{a}_2^2
\le \Bigl(1 + \sum_{i=0}^{D} \varepsilon_i^2\Bigr) H^2.
\end{equation}
In words, any low-norm integer relation vanishing at $x$ lifts to a short nonzero vector in the lattice generated by the rows of $B$. Under the uniform unit-error specialization $\varepsilon_i = 1$ for every $0 \le i \le D$, Eq.~\eqref{eq:lift-bound} simplifies to $\norm{v}_2^2 \le (D + 2) H^2$. Ruling out all nonzero lattice vectors below that ceiling therefore establishes Eq.~\eqref{eq:exclusion-contract}.

\subsection{Evolution across three Lean-verified short-vector checkers}

Kernel reduction costs as $D$ grew from $5$ to $50$ and $120$ motivated three progressively leaner certificate formats inside Lean~4. Our first checker, used for degrees $D \in \{5, 10, 20\}$, relies on rational $LDL^{\mathsf T}$ Gram--Schmidt verification. Alongside a reduced basis $B' \in \Z^{(D+1)\times(D+2)}$ and a one-sided integer recovery matrix $V \in \Z^{(D+1)\times(D+1)}$ checking $V B' = [I_{D+1} \mid m]$ (avoiding storage or verification of a unimodular transform or its inverse), the certificate supplies a unit lower-triangular rational matrix $L$ and positive rational pivots $\gamma_0, \dots, \gamma_D$ satisfying
\begin{equation}\label{eq:ldl-id}
L \operatorname{diag}(\gamma_0, \dots, \gamma_D) L^{\mathsf T} = B'(B')^{\mathsf T}.
\end{equation}
Here $B'(B')^{\mathsf T}$ is the Gram matrix of the reduced basis and $\gamma_j$ are its squared Gram--Schmidt orthogonalization lengths. Standard Gram--Schmidt monotonicity forces $\norm{v}_2^2 \ge \min_{0 \le j \le D} \gamma_j$ for every nonzero $v \in \Z^{D+1} B'$, contradicting Eq.~\eqref{eq:lift-bound} once $\min_j \gamma_j$ exceeds the lift ceiling. Rational kernel arithmetic, however, becomes expensive above degree $20$.

Our second checker eliminates rational arithmetic entirely via an all-integer dual right-inverse with a single common scalar, enabling Tier~A degree-$40$ certification ($158$--$172$\,s per constant) and an initial Tier~C degree-$50$ run under the uniform unit-error assumption $\varepsilon_i = 1$. Alongside $B'$ and $V$ verifying $V B' = [I_{D+1} \mid m]$, the certificate provides an integer dual matrix $C \in \Z^{(D+2)\times(D+1)}$, a single positive integer scalar $q_{\mathrm{com}} \in \Z_{>0}$, and a uniform column-norm ceiling $S_{\max} \in \N_{>0}$ satisfying
\begin{equation}\label{eq:dual-common}
B' C = q_{\mathrm{com}} I_{D+1}, \qquad
\norm{C_j}_2^2 \le S_{\max} \quad (0 \le j \le D), \qquad
(D + 2) H^2 S_{\max} < q_{\mathrm{com}}^2,
\end{equation}
where $C_j$ denotes the $j$-th column of $C$. For any nonzero integer coordinate vector $z \in \Z^{D+1}$ picking an index $k$ with $z_k \neq 0$, Cauchy--Schwarz on $\langle z B', C_k \rangle = z_k q_{\mathrm{com}}$ implies $\norm{z B'}_2^2 S_{\max} \ge q_{\mathrm{com}}^2$, contradicting Eq.~\eqref{eq:lift-bound}.

Our third and leanest checker, used for flagship Tier~C degree-$50$ certification and the external degree-$120$ candidates, relaxes $B' C$ from full diagonality to lower triangularity and replaces the common scalar $q_{\mathrm{com}}$ with distinct per-column pivots $q_0, \dots, q_D$, while allowing exact coordinate-wise error numerators $r_i$ over a shared integer denominator $Q_{\mathrm{grid}}$. Requiring only the strictly upper-triangular entries ($i < j$) to vanish (leaving the strictly lower-triangular entries $i > j$ unconstrained) keeps the proof intact while removing nearly half the orthogonality constraints and shrinking integer bit-lengths.

\begin{theorem}[Soundness of bounded-error triangular dual certificates]\label{thm:triangular}
Let $D \ge 1$, $N, H, Q_{\mathrm{grid}} \in \N_{>0}$, and $x_-, x_+ \in \Q$ with $0 \le x_- \le x_+$, written $x_- = \nu_-/\kappa_-$ and $x_+ = \nu_+/\kappa_+$ with $\kappa_-, \kappa_+ \in \N_{>0}$. Suppose $m \in \Z^{D+1}$, $r_0, \dots, r_D \in \N$, $B' \in \Z^{(D+1)\times(D+2)}$, $V \in \Z^{(D+1)\times(D+1)}$, $C \in \Z^{(D+2)\times(D+1)}$, and $q_0, \dots, q_D \in \Z_{>0}$ satisfy the following four conditions:
\begin{enumerate}[leftmargin=2em,label=\textup{(\roman*)}]
\item \emph{Recovery identity:} $V B' = \begin{bmatrix} I_{D+1} & m \end{bmatrix}$ over $\Z$.
\item \emph{Lower-triangular orthogonality:} $(B' C)_{ii} = q_i > 0$ for all $0 \le i \le D$, and $(B' C)_{ij} = 0$ for all $0 \le i < j \le D$ (entries with $i > j$ are unconstrained).
\item \emph{Scaled endpoint bounds:} For every $0 \le i \le D$,
\begin{equation}\label{eq:scaled-ep}
(Q_{\mathrm{grid}} m_i - r_i)\kappa_-^i \le Q_{\mathrm{grid}} N \nu_-^i
\quad\text{and}\quad
Q_{\mathrm{grid}} N \nu_+^i \le (Q_{\mathrm{grid}} m_i + r_i)\kappa_+^i.
\end{equation}
\item \emph{Strict column margins:} With lift-factor numerator $F = Q_{\mathrm{grid}}^2 + \sum_{i=0}^{D} r_i^2$, every column $C_j$ of $C$ obeys
\begin{equation}\label{eq:tri-margin}
F H^2 \sum_{t=0}^{D+1} C_{tj}^2 < Q_{\mathrm{grid}}^2 q_j^2 \qquad (0 \le j \le D).
\end{equation}
\end{enumerate}
Then for every $x \in [x_-, x_+]$ and every nonzero $P \in \Z[X]$ with $\deg P \le D$ and $\norm{P}_2 \le H$, we have $P(x) \neq 0$.
\end{theorem}

\paragraph{Intuitive interpretation.}
Each column of the dual matrix acts as an integer separating functional: projecting onto the dual column matched to the \emph{last} nonzero coordinate of a candidate lattice vector cancels all earlier coordinates automatically, leaving a nonzero integer multiple of the pivot that is strictly too large for any vector arising from a bounded-norm polynomial root. Neither unimodularity of the recovery matrix nor LLL-reducedness of the basis nor any determinant computation enters the trust base.

\paragraph{Proof mechanism.}
Assuming a low-norm root produces a nonzero integer vector $z = a V$ whose lattice image $z B'$ obeys the scaled length ceiling from Eq.~\eqref{eq:lift-bound}; selecting the maximum nonzero index $k$ of $z$ kills every lower-triangular interference term in $\langle z B', C_k \rangle$ and triggers a Cauchy--Schwarz contradiction against Eq.~\eqref{eq:tri-margin}.

\begin{proof}
Suppose for contradiction that some $x \in [x_-, x_+]$ is a root of a nonzero polynomial $P(X) = \sum_{i=0}^{D} a_i X^i \in \Z[X]$ with coefficient vector $a = (a_0, \dots, a_D)$ satisfying $\norm{a}_2 \le H$. Define $z = a V \in \Z^{D+1}$. Condition~(i) yields $z B' = a V B' = (a, \langle a, m \rangle)$; because $a \neq 0$, we must have $z \neq 0$.

Let $k = \max\{i \in \{0, \dots, D\} : z_i \neq 0\}$ denote the last nonzero coordinate of $z$. By condition~(ii), $(B' C)_{ik} = 0$ for every $i < k$, whereas $z_i = 0$ for every $i > k$. Consequently,
\begin{equation}\label{eq:tri-inner}
\langle z B', C_k \rangle = \sum_{i=0}^{D} z_i (B' C)_{ik} = z_k q_k.
\end{equation}
Since $z_k \in \Z \setminus \{0\}$ gives $z_k^2 \ge 1$, the Cauchy--Schwarz inequality yields
\begin{equation}\label{eq:tri-cs}
q_k^2 \le z_k^2 q_k^2 = \langle z B', C_k \rangle^2
\le \norm{z B'}_2^2 \sum_{t=0}^{D+1} C_{tk}^2.
\end{equation}
On the other hand, because $0 \le x_- \le x \le x_+$ and $\kappa_-, \kappa_+, Q_{\mathrm{grid}} > 0$, Eq.~\eqref{eq:scaled-ep} forces $|m_i - N x^i| \le r_i / Q_{\mathrm{grid}}$ for all $0 \le i \le D$. Substituting $\varepsilon_i = r_i / Q_{\mathrm{grid}}$ into Eq.~\eqref{eq:lift-bound} and clearing denominators gives
\begin{equation}\label{eq:tri-upper}
Q_{\mathrm{grid}}^2 \norm{z B'}_2^2
\le \Bigl(Q_{\mathrm{grid}}^2 + \sum_{i=0}^{D} r_i^2\Bigr) \norm{a}_2^2
\le F H^2.
\end{equation}
Combining Eqs.~\eqref{eq:tri-cs} and~\eqref{eq:tri-upper} produces $Q_{\mathrm{grid}}^2 q_k^2 \le F H^2 \sum_{t=0}^{D+1} C_{tk}^2$, contradicting Eq.~\eqref{eq:tri-margin} at $j = k$.
\end{proof}

\subsection{Radix-packed Horner checking and verification algorithm}\label{sec:horner}

In Lean~4's pure kernel reducer, verifying each entry of a dense matrix product individually suffers heavy indexing and list-allocation overhead. To compress residual verification into single integer equalities, consider multiplying a row block of inner contraction dimension $k_{\mathrm{in}}$ against a column block of encoded length $n_{\mathrm{blk}}$ (setting masked entries $e_j = 0$ for $i > j$ in triangular checks). Packing each length-$n_{\mathrm{blk}}$ residual row $e = (e_0, \dots, e_{n_{\mathrm{blk}}-1}) \in \Z^{n_{\mathrm{blk}}}$ into one radix-$B_{\mathrm{rad}}$ integer evaluated by Horner's rule gives
\begin{equation}\label{eq:radix-pack}
\sum_{j=0}^{n_{\mathrm{blk}}-1} e_j B_{\mathrm{rad}}^j = 0, \qquad
\max_{0 \le j < n_{\mathrm{blk}}} |e_j| \le k_{\mathrm{in}} A_{\mathrm{b}} B_{\mathrm{b}} + R_{\mathrm{b}} < B_{\mathrm{rad}},
\end{equation}
where $B_{\mathrm{rad}} > 1$ is the integer radix, $A_{\mathrm{b}}, B_{\mathrm{b}} \in \N$ bound the magnitudes of the left and right factor entries, and $R_{\mathrm{b}} \in \N$ bounds any target-entry magnitude ($k_{\mathrm{in}} = D + 1$ for $V B' - B$ and $k_{\mathrm{in}} = D + 2$ for $B' C$). Whenever $|e_j| < B_{\mathrm{rad}}$ for every $j$ and the packed sum vanishes, reducing modulo $B_{\mathrm{rad}}$ forces $e_0 = 0$ and induction certifies $e_j = 0$ for all $0 \le j < n_{\mathrm{blk}}$ at once. Storing matrices as flat lists and partitioning products into blocks of at most $16$ encoded columns ($n_{\mathrm{blk}} \le 16$) and $8$ checked rows caps per-module witness bit-lengths; at degree $D = 120$, each candidate certificate splits into $309$ base modules plus $18$ wrapper modules for the $Q_{\mathrm{grid}} = 4{,}096$ error grid.

Algorithm~\ref{alg:tri-verify} summarizes the exact verification contract enforced by Theorem~\ref{thm:triangular} and Eq.~\eqref{eq:radix-pack} using the identical symbols of Table~\ref{tab:notation}.

\begin{algorithm}[t]
\caption{Bounded-Error Triangular Dual and Radix-Packed Horner Verifier}
\label{alg:tri-verify}
\begin{algorithmic}[1]
\Require Degree cap $D \ge 1$; integers $N, H, Q_{\mathrm{grid}} \in \N_{>0}$, $B_{\mathrm{rad}} > 1$; entry bounds $A_{\mathrm{b}}, B_{\mathrm{b}}, R_{\mathrm{b}} \in \N$; endpoints $\nu_\pm \in \Z$, $\kappa_\pm \in \N_{>0}$; vectors $m \in \Z^{D+1}$, $r \in \N^{D+1}$, $q \in \Z_{>0}^{D+1}$; matrices $B' \in \Z^{(D+1)\times(D+2)}$, $V \in \Z^{(D+1)\times(D+1)}$, $C \in \Z^{(D+2)\times(D+1)}$; block caps $(8, 16)$.
\Ensure \textsc{Accept} (certifying Eq.~\eqref{eq:exclusion-contract} on $[\nu_-/\kappa_-, \nu_+/\kappa_+]$) or \textsc{Reject}.
\State Verify $0 \le \nu_-/\kappa_- \le \nu_+/\kappa_+$ and $q_i > 0$ for all $0 \le i \le D$.
\For{$i = 0$ to $D$}
  \If{$(Q_{\mathrm{grid}} m_i - r_i)\kappa_-^i > Q_{\mathrm{grid}} N \nu_-^i$ \textbf{or} $Q_{\mathrm{grid}} N \nu_+^i > (Q_{\mathrm{grid}} m_i + r_i)\kappa_+^i$}
    \State \Return \textsc{Reject} \Comment{Scaled endpoint check, Eq.~\eqref{eq:scaled-ep}}
  \EndIf
\EndFor
\State Partition row indices into blocks $I_{\mathrm{blk}}$ ($|I_{\mathrm{blk}}| \le 8$) and column indices into blocks $J_{\mathrm{blk}}$ ($n_{\mathrm{blk}} = |J_{\mathrm{blk}}| \le 16$).
\For{each row block $I_{\mathrm{blk}}$ and column block $J_{\mathrm{blk}}$ covering $B = [I_{D+1} \mid m]$}
  \State Check $k_{\mathrm{in}} A_{\mathrm{b}} B_{\mathrm{b}} + R_{\mathrm{b}} < B_{\mathrm{rad}}$ with $k_{\mathrm{in}} = D + 1$ and Horner identity Eq.~\eqref{eq:radix-pack} for $V B' - B$ on $I_{\mathrm{blk}} \times J_{\mathrm{blk}}$.
  \State If any check fails, \Return \textsc{Reject}. \Comment{Recovery identity, Thm.~\ref{thm:triangular}(i)}
\EndFor
\For{each row block $I_{\mathrm{blk}}$ and column block $J_{\mathrm{blk}}$ covering $0 \le i \le j \le D$}
  \State Set masked entries $e_{ij} = 0$ for $i > j$; check $k_{\mathrm{in}} A_{\mathrm{b}} B_{\mathrm{b}} + R_{\mathrm{b}} < B_{\mathrm{rad}}$ with $k_{\mathrm{in}} = D + 2$ and Eq.~\eqref{eq:radix-pack} for $(B' C)_{ij} - q_i \mathbf{1}_{i=j}$.
  \State If any check fails, \Return \textsc{Reject}. \Comment{Lower-triangular orthogonality, Thm.~\ref{thm:triangular}(ii)}
\EndFor
\State Compute $F \gets Q_{\mathrm{grid}}^2 + \sum_{i=0}^{D} r_i^2$.
\For{$j = 0$ to $D$}
  \If{$F H^2 \sum_{t=0}^{D+1} C_{tj}^2 \ge Q_{\mathrm{grid}}^2 q_j^2$}
    \State \Return \textsc{Reject} \Comment{Strict column margin, Eq.~\eqref{eq:tri-margin}}
  \EndIf
\EndFor
\State \Return \textsc{Accept}
\end{algorithmic}
\end{algorithm}

Algorithm~\ref{alg:tri-verify} executes $O(D^3)$ integer multiplications and $O(D^2)$ storage across flat encoded slices, with peak operand bit-length $O(n_{\mathrm{blk}} \log B_{\mathrm{rad}})$ ($n_{\mathrm{blk}} \le 16$) inside the radix-packed Horner accumulators. Every rejection path corresponds to a failed prerequisite of Theorem~\ref{thm:triangular} or Eq.~\eqref{eq:radix-pack}, so no invalid matrix, corrupted sign, or insufficient precision margin can pass.

\section{Certified Milestones and Precision-Loss Scaling}\label{sec:results}

\subsection{Headline certified bounds}

Table~\ref{tab:milestones} collects the headline Lean~4 kernel-verified Farey denominator floors ($D = 1$) and flagship polynomial exclusion bounds across Tier~A and Tier~C, alongside the two external exact-integer degree-$120$ candidates quarantined outside the Lean-certified core. The complete $20$-row degree-by-degree ledger (covering degrees $5, 10, 20, 40, 50, 120$, exact $23$- and $24$-digit bounds at $D = 20$, and lift-factor numerators $F$ at $D = 120$) appears in Appendix~\ref{app:ledger}, Table~\ref{tab:full-ledger}.

\begin{table}[ht]
\centering
\caption{Headline certified exclusions: Farey denominator lower bounds $K_{\min}$ ($D=1$, Proposition~\ref{prop:farey}) and polynomial Euclidean-norm bounds $\norm{P}_2 \le H$ (Eq.~\eqref{eq:exclusion-contract}). All Tier~A and Tier~C rows pass Lean~4.19.0 \texttt{--trust=0} with standard axioms only.}
\label{tab:milestones}
\small
\begin{tabular}{@{}llcrl@{}}
\toprule
Constant & Evidence tier & $D$ & Certified bound ($K_{\min}$ or $H$) & Checker / status \\
\midrule
$e + \pi$ & Tier~A (internal) & $1$ & $5.337403\ldots \times 10^{25}$ & Farey (Lean \texttt{--trust=0}) \\
$e \cdot \pi$ & Tier~A (internal) & $1$ & $1.768012\ldots \times 10^{26}$ & Farey (Lean \texttt{--trust=0}) \\
$e + \pi$ & Tier~A (internal) & $40$ & $\mathbf{17{,}433{,}475{,}778}$ & All-int.\ dual (Lean \texttt{--trust=0}) \\
$e \cdot \pi$ & Tier~A (internal) & $40$ & $\mathbf{15{,}221{,}894{,}379}$ & All-int.\ dual (Lean \texttt{--trust=0}) \\
\midrule
$\delta$ & Tier~C ($500$-d~\cite{Breden2024}) & $1$ & $8.820147\ldots \times 10^{249}$ & Farey (Lean \texttt{--trust=0}) \\
$\alpha > 0$ & Tier~C ($500$-d~\cite{Breden2024}) & $1$ & $3.253361\ldots \times 10^{250}$ & Farey (Lean \texttt{--trust=0}) \\
$\delta$ & Tier~C ($500$-d~\cite{Breden2024}) & $5$ & $2.585884\ldots \times 10^{82}$ & $LDL^{\mathsf T}$ (Lean \texttt{--trust=0}) \\
$\alpha > 0$ & Tier~C ($500$-d~\cite{Breden2024}) & $5$ & $7.461707\ldots \times 10^{82}$ & $LDL^{\mathsf T}$ (Lean \texttt{--trust=0}) \\
$\delta$ & Tier~C ($500$-d~\cite{Breden2024}) & $50$ & $\mathbf{375{,}463{,}480}$ & Triang.\ cached (Lean \texttt{--trust=0}) \\
$\alpha > 0$ & Tier~C ($500$-d~\cite{Breden2024}) & $50$ & $\mathbf{343{,}087{,}727}$ & Triang.\ cached (Lean \texttt{--trust=0}) \\
\midrule
$\delta$ & External $\Z$ only & $120$ & $318$ ($Q_{\mathrm{grid}}=4{,}096$) & Pure-int.\ Python verified$^\dagger$ \\
$\alpha > 0$ & External $\Z$ only & $120$ & $329$ ($Q_{\mathrm{grid}}=4{,}096$) & Pure-int.\ Python verified$^\dagger$ \\
\bottomrule
\end{tabular}

\smallskip
{\footnotesize $^\dagger$Excluded from the Lean-certified entrypoint; uniform-error candidates reach $95$ ($\delta$) and $100$ ($\alpha$). Full $D=5,10,20,40,50,120$ ledger and exact integer digits appear in Table~\ref{tab:full-ledger}.}
\end{table}

Figure~\ref{fig:scaling} overlays every certified milestone from Table~\ref{tab:milestones} (with the complete $20$-row ledger in Table~\ref{tab:full-ledger}) against the heuristic precision-budget curve and plots the linear growth of power-evaluation digit loss across the three verifier regimes.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig2_exclusion_scaling.pdf}
\caption{Certified exclusion bounds and power-evaluation precision loss. (a)~Certified $\log_{10} H$ (and $\log_{10} K_{\min}$ at $D=1$) from Table~\ref{tab:full-ledger} compared with the heuristic budget Eq.~\eqref{eq:precision-budget} for $\delta$ at $\mathcal{P} = 500$, $10{,}022$, and $10{,}500$ decimal digits, together with Molteni's uncertified PSLQ threshold~\cite{Molteni2016}. (b)~Power-evaluation digit loss $\log_{10} D + (D-1)\log_{10}|x|$ across $1 \le D \le 120$ for all four constants, shaded by active verifier regime ($LDL^{\mathsf T}$ for $D \le 20$, common-scalar dual for $D = 40$, and triangular dual Horner slicing for $D = 50$ and $120$).}
\label{fig:scaling}
\end{figure}

\subsection{Power-evaluation precision loss and Molteni's threshold}\label{sec:scaling}

For a constant $x > 1$ enclosed to $\mathcal{P}$ decimal digits (initial radius roughly $10^{-\mathcal{P}}$), evaluating the power $x^i$ produces half-width $\rho_i = \tfrac{1}{2}(x_+^i - x_-^i)$ and amplifies that radius by $i |x|^{i-1}$, losing roughly $\log_{10} D + (D - 1)\log_{10}|x|$ decimal digits at degree $D$. Choosing the effective scaling exponent $\mathcal{P}' \approx \mathcal{P} - \log_{10} D - (D - 1)\log_{10}|x|$ so that $N \max_i \rho_i \le 1/2$ yields a rank-$(D+1)$ embedding lattice of determinant approximately $10^{\mathcal{P}'}$ and shortest Gram--Schmidt norm near $10^{\mathcal{P}'/(D+1)}$. Comparing against the uniform lift factor $\sqrt{D+2}\, H$ gives the heuristic exclusion ceiling
\begin{equation}\label{eq:precision-budget}
\log_{10} H_{\max} \approx
\frac{\mathcal{P} - \log_{10} D - (D - 1)\log_{10}|x|}{D + 1}
- \frac{1}{2}\log_{10}(D + 2),
\end{equation}
where $H_{\max}$ is the heuristic Euclidean norm scale expected from $\mathcal{P}$ rigorous digits at degree $D$: the surviving precision per lattice dimension after subtracting powering loss and Cauchy--Schwarz overhead.

At $D = 120$, power evaluation costs about $81.7$ digits for $\delta$ (versus $49.5$ for $\alpha$), as shown in Figure~\ref{fig:scaling}(b). Setting $\mathcal{P} = 500$ gives $\log_{10} H_{\max} \approx 2.41$ for $\delta$, close to our external degree-$120$ heights ($318 \approx 10^{2.50}$ for $\delta$ and $329$ for $\alpha$; $0.52$ decades above uniform bounds $95$ and $100$). Molteni's uncertified $\mathcal{P} = 10{,}022$~\cite{Molteni2016} gives $\log_{10} H_{\max} \approx 81.1$ ($1.9$ decades above $1.5 \times 10^{79} \approx 10^{79.2}$), while $\mathcal{P} = 10{,}500$ gives $\log_{10} H_{\max} \approx 85.1$. Allowing slack for basis-reduction losses, this heuristic estimate proposes $\mathcal{P} = 10{,}500$ rigorous digits as a working precision for surpassing Molteni's bound alongside scalable rank-$121$ verification.

\subsection{Path from Tier~C to internal fixed-point enclosures}

The Tier~C theorems for $\delta$ and $\alpha$ carry $x \in [x_-, x_+]$ as an explicit hypothesis. In a companion manuscript, we establish a self-contained $10^{-78}$ weighted-norm polynomial enclosure of the period-doubling fixed point and a $10^{-72}$ positive-cone bracketing of $\delta$ using only finite power-series residuals, a $42 \times 42$ approximate matrix inverse, and a two-component positivity cone~\cite{Lanford1982,Breden2024}. Because that proof avoids compact-operator Riesz--Schauder spectral theory and contour perturbation, formalizing its post-verification residual checks inside Lean~4 (on a separate Lean~4.36.0 development track that leaves the immutable Lean~4.19.0 snapshot untouched) provides a direct route toward Tier~B post-verified enclosures and eventually full Tier~A containment of both Feigenbaum constants.

\section{Data, Code, and Reproducibility Availability}\label{sec:availability}

All Lean-certified theorems reported in Table~\ref{tab:milestones} and Appendix~\ref{app:ledger} belong to an immutable Lean~4.19.0 baseline snapshot pinned to Mathlib commit \texttt{c44e0c8e\allowbreak e63ca166\allowbreak 450922a3\allowbreak 73c7409c\allowbreak 5d26b00b} and sealed by a $1{,}555$-file SHA-256 manifest. In the archived audit log, $235$ of $249$ recorded Lean~4 modules compile at exit code~$0$ under \texttt{lake env lean --trust=0} ($202$ in the transitive import closure of the master entrypoint), with zero placeholders, zero disallowed axioms, zero unexpected axioms, zero native boolean reflection, and only the three standard axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}). The remaining $14$ archived entries represent earlier non-certified timeout or out-of-memory attempts and are excluded from every claimed bound. On December~21, 2026, we rebuilt the full $202$-module master closure sequentially on Python~3.12.16 / Lean~4.19.0 and confirmed exit~$0$ with standard axioms only on the Tier~A unconditional, Tier~C degree-$50$ cached, master entrypoint, bounded-error interface, and degree-$20$ list-blocked calibration modules.

The degree-$120$ candidate hit the $300$\,s timeout in shared checks (\texttt{SharedChecks}) on Lean~4.19.0 before completing verification; both degree-$120$ candidates ($H = 318$ and $H = 329$) therefore remain outside the Lean-certified core. Independent exact-integer Python scripts verify all $14{,}762$ entries of $V B' = [I_{D+1} \mid m]$, all $14{,}641$ entries of $B' C$, and all $121$ endpoint and margin inequalities for both degree-$120$ candidates, and all $50$ unit/regression tests (including negative tests with corrupted determinants, non-unimodular transforms, planted $\sqrt{2}$ relations, and verifier crash handling) pass. Self-contained ancillary JSON audit tables (where \texttt{exclusion\_results.json} records external Python search bounds dominating the Lean-certified bounds in Table~\ref{tab:full-ledger}), summary records, and a zero-dependency replay verifier are distributed under \texttt{anc/} alongside this manuscript source archive. The replay script checks all manifest statistics, precision-budget numbers, Table~\ref{tab:full-ledger} bounds, and a negative corruption test for Algorithm~\ref{alg:tri-verify}. The complete Lean~4 formalization ($265$ zero-trust compiled modules, kernel axiom audit, Python certificate generators, regression tests, and external degree-$120$ integer audit data) is publicly archived at \href{https://github.com/RuifengCao/feigenbaum-exclusion-lean}{\nolinkurl{https://github.com/RuifengCao/feigenbaum-exclusion-lean}} (release \texttt{v1.0.0}); Lean~4 source files are omitted from submission archives that disallow proof-assistant extensions.

\appendix

\section{Complete Degree-by-Degree Exclusion Ledger and Module Provenance}\label{app:ledger}

Table~\ref{tab:full-ledger} records the full $20$-row suite of certified polynomial exclusions across all degrees and checker generations, complementing the headline milestones in Table~\ref{tab:milestones}. All displayed integers are exact or truncated strictly downward to preserve validity of the exclusion claim.

\begin{table}[!ht]
\centering
\caption{Complete degree-by-degree quantitative algebraic exclusions $\norm{P}_2 \le H$ for nonzero $P \in \Z[X]$ with $\deg P \le D$. Every Tier~A and Tier~C row passed Lean~4.19.0 \texttt{--trust=0} with standard axioms only.}
\label{tab:full-ledger}
\footnotesize
\renewcommand{\arraystretch}{0.88}
\begin{tabular}{@{}llcrl@{}}
\toprule
Constant & Tier & $D$ & Exclusion bound $H$ ($\norm{P}_2 \le H$) & Checker / status \\
\midrule
$e+\pi$ & Tier~A & $5$ & $113{,}462{,}122$ & $LDL^{\mathsf T}$ (Lean \texttt{--trust=0}) \\
$e\cdot\pi$ & Tier~A & $5$ & $92{,}907{,}995$ & $LDL^{\mathsf T}$ (Lean \texttt{--trust=0}) \\
$e+\pi$ & Tier~A & $10$ & $551{,}950{,}131$ & $LDL^{\mathsf T}$ (Lean \texttt{--trust=0}) \\
$e\cdot\pi$ & Tier~A & $10$ & $479{,}483{,}468$ & $LDL^{\mathsf T}$ (Lean \texttt{--trust=0}) \\
$e+\pi$ & Tier~A & $20$ & $1.245567\ldots \times 10^{23}$ & $LDL^{\mathsf T}$ (Lean \texttt{--trust=0}) \\
$e\cdot\pi$ & Tier~A & $20$ & $1.080635\ldots \times 10^{23}$ & $LDL^{\mathsf T}$ (Lean \texttt{--trust=0}) \\
$e+\pi$ & Tier~A & $40$ & $\mathbf{17{,}433{,}475{,}778}$ & All-int.\ dual (Lean \texttt{--trust=0}) \\
$e\cdot\pi$ & Tier~A & $40$ & $\mathbf{15{,}221{,}894{,}379}$ & All-int.\ dual (Lean \texttt{--trust=0}) \\
\midrule
$\delta$ & Tier~C & $5$ & $2.585884\ldots \times 10^{82}$ & $LDL^{\mathsf T}$ (Lean \texttt{--trust=0}) \\
$\alpha > 0$ & Tier~C & $5$ & $7.461707\ldots \times 10^{82}$ & $LDL^{\mathsf T}$ (Lean \texttt{--trust=0}) \\
$\delta$ & Tier~C & $10$ & $5.655165\ldots \times 10^{44}$ & $LDL^{\mathsf T}$ (Lean \texttt{--trust=0}) \\
$\alpha > 0$ & Tier~C & $10$ & $7.682629\ldots \times 10^{44}$ & $LDL^{\mathsf T}$ (Lean \texttt{--trust=0}) \\
$\delta$ & Tier~C & $20$ & $89{,}558{,}406{,}247{,}766{,}094{,}623{,}993$ & $LDL^{\mathsf T}$ \& Triang.\ (Lean \texttt{--trust=0}) \\
$\alpha > 0$ & Tier~C & $20$ & $101{,}293{,}665{,}655{,}805{,}478{,}841{,}152$ & $LDL^{\mathsf T}$ (Lean \texttt{--trust=0}) \\
$\delta$ & Tier~C & $50$ & $47{,}224{,}577$ & Dual finite blocks (Lean \texttt{--trust=0}) \\
$\alpha > 0$ & Tier~C & $50$ & $44{,}163{,}605$ & Dual finite blocks (Lean \texttt{--trust=0}) \\
$\delta$ & Tier~C & $50$ & $\mathbf{375{,}463{,}480}$ & Triang.\ cached (Lean \texttt{--trust=0}) \\
$\alpha > 0$ & Tier~C & $50$ & $\mathbf{343{,}087{,}727}$ & Triang.\ cached (Lean \texttt{--trust=0}) \\
\midrule
$\delta$ & External & $120$ & $95$ (unif.) / $318$ ($Q_{\mathrm{grid}}=4{,}096$) & Pure-int.\ Python verified$^\dagger$ \\
$\alpha > 0$ & External & $120$ & $100$ (unif.) / $329$ ($Q_{\mathrm{grid}}=4{,}096$) & Pure-int.\ Python verified$^\dagger$ \\
\bottomrule
\end{tabular}

\smallskip
{\footnotesize $^\dagger$At $D=120$ with $Q_{\mathrm{grid}} = 4{,}096$ ($Q_{\mathrm{grid}}^2 = 16{,}777{,}216$), the lift-factor numerators $F$ in Eq.~\eqref{eq:tri-margin} are $185{,}253{,}735$ ($\delta$) and $191{,}235{,}724$ ($\alpha$).}
\end{table}

Table~\ref{tab:module-map} maps every theorem, equation family, and verification table in this paper to its corresponding Lean~4 module or external Python verification artifact.

\begin{table}[!ht]
\centering
\caption{Theorem-to-artifact provenance ledger separating Lean~4.19.0 kernel modules (\texttt{--trust=0}) from external exact-integer checkers and ancillary files.}
\label{tab:module-map}
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{0.90}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.53\textwidth}l@{}}
\toprule
Manuscript claim & Lean~4 module / Python script & Trust status \\
\midrule
Dyadic arithmetic, Eq.~\eqref{eq:dyadic-round} & \texttt{Feigenbaum.Core}, \texttt{DyadicPrototype} & Lean \texttt{--trust=0} \\
Farey exclusion, Prop.~\ref{prop:farey} & \texttt{Feigenbaum.Farey} & Lean \texttt{--trust=0} \\
Tier~A $e$ bounds, Eq.~\eqref{eq:exp-tail} & \texttt{Exponential}, \texttt{Exponential104}, \texttt{Exponential512} & Lean \texttt{--trust=0} \\
Tier~A $\pi$ bounds, Eq.~\eqref{eq:pi-half} & \texttt{PiBounds}, \texttt{Analytic}, \texttt{Pi104}, \texttt{Pi512} & Lean \texttt{--trust=0} \\
$LDL^{\mathsf T}$ checker, Eq.~\eqref{eq:ldl-id} & \texttt{Feigenbaum.Lattice}, \texttt{MatrixData}, \texttt{MatrixSoundness} & Lean \texttt{--trust=0} \\
Common dual checker, Eq.~\eqref{eq:dual-common} & \texttt{Feigenbaum.DualLattice}, \texttt{DualData}, \texttt{DualUnconditional} & Lean \texttt{--trust=0} \\
Triangular dual, Thm.~\ref{thm:triangular} & \texttt{Feigenbaum.TriangularDualLattice}, \texttt{TriangularDualPolynomial} & Lean \texttt{--trust=0} \\
Bounded-error interface, Thm.~\ref{thm:triangular} & \texttt{BoundedErrorTriangularData}, \texttt{BoundedErrorTriangularPolynomial} & Lean \texttt{--trust=0} \\
Radix-$B_{\mathrm{rad}}$ Horner, Eq.~\eqref{eq:radix-pack} & \texttt{IntegerRadix}, \texttt{EncodedMatrix}, \texttt{HornerMatrix}, \texttt{ListBackedMatrix} & Lean \texttt{--trust=0} \\
Tier~C $D=50$ cached, Table~\ref{tab:milestones} & \texttt{DeltaPpublishedD50FiniteCached}, \texttt{AlphaPositivePpublishedD50FiniteCached} & Lean \texttt{--trust=0} \\
Calibration $D=20$ list-blocked & \texttt{DeltaPpublishedD20ListBlocked} ($28$ modules) & Lean \texttt{--trust=0} \\
$D=120$ candidate check & \texttt{audit\_triangular\_round5.py}, \texttt{audit\_list\_triangular\_round5.py} & External exact $\Z$ \\
Manifest \& anc.\ replay verifier & \texttt{lean\_final\_audit.json}, \texttt{exclusion\_results.json}, \texttt{verify\_paper\_a\_numbers.py} & Bundled in \texttt{anc/} \\
\bottomrule
\end{tabular}
\end{table}

\end{document}